\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,63,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The smooth Hurder-Vogt frame orbit in codimensions seven and eight},
 pdfauthor={Nuutti Kuosa},
 pdfsubject={Geometric topology and algebraic topology},
 pdfkeywords={Haefliger structures, frame orbit, Pontryagin classes, obstruction theory},
 bookmarksnumbered=true]{hyperref}
\newtheorem{mainresult}{Theorem}

\newtheorem{mainprop}[mainresult]{Proposition}
\newtheorem{maincor}[mainresult]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\fib}{\operatorname{hofib}}
\newcommand{\eps}{\varepsilon}
\title{\vspace{-2em}\bfseries\LARGE The smooth Hurder--Vogt frame orbit\\[2pt]
in codimensions seven and eight}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small December 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that the smooth Hurder--Vogt frame orbit is null-homotopic in codimensions seven
and eight. The proof uses the classical Mather--Thurston connectivity bound. In rank seven
we compare a fixed partial section with lifts over three products of complex projective
spaces. The resulting obstruction coefficients are killed by two. A map from the rotation
group to the eleven-sphere supplies the same factor of two, giving an integral
null-homotopy of the entire orbit. An octonionic section gives the rank-eight case. We
also obtain a sufficient condition for lifting oriented seven-plane bundles in dimension
twelve. For every $q\ge 3$ with $q\equiv 3\pmod 4$, every oriented $q$-plane bundle over a
CW complex of dimension at most $q+4$ is the normal bundle of a smooth Haefliger
structure. This bound is sharp for $q=3$. In the Riemannian problem we identify the
rank-four exception to a stated nontriviality range.
\end{abstract}

\section{The frame orbit and the lifting problem}\label{intro}

Write $\Gamma_q^{+,\infty}$ for the \'etale groupoid of germs of orientation-preserving
smooth local diffeomorphisms of $\R^q$. Put
\[
 E_q=B\Gamma_q^{+,\infty},\qquad B_q=B\SO(q),\qquad
 \nu_q:E_q\longrightarrow B_q,\qquad F_q=\fib(\nu_q).
\]
The derivative defines the normal classifier $\nu_q$ using $B\mathrm{GL}_q^+(\R)\simeq
B_q$. We model $F_q$ by the principal right bundle $\nu_q^*E\SO(q)$ over a CW model of
$E_q$. A frame determines an orientation, so passage to the oriented problem preserves the
framed fiber. For $x_q\in F_q$ the orbit
\[
 \iota_q:\SO(q)\longrightarrow F_q,\qquad g\longmapsto x_q g
\]
represents the connecting map $\Omega B_q\to F_q$ up to the conventional inversion. Path
connectedness makes the choice of $x_q$ immaterial.

The change of coordinates $(g,u)\mapsto(g,gu)$ on $\SO(q)\times\R^q$ takes the product
foliation to the graph foliation. It fixes the zero section and changes the normal frame
there by $g$, or by $g^{-1}$ in the opposite convention. Thus the question of Vogt
\cite[F.2.1]{List}, Hurder \cite[Problem 14.3]{Problems} and Nariman--Yazdi \cite[Question
9.2]{NY} asks whether $\iota_q$ is null-homotopic.

\begin{mainresult}\label{A}
The smooth frame orbit $\iota_7:\SO(7)\to F_7$ is null-homotopic.
\end{mainresult}
\begin{mainprop}\label{B}
If $\iota_7$ is null-homotopic, then $\iota_8$ is null-homotopic.
\end{mainprop}

Both conclusions are integral and unstable. In particular
$\Omega E_q\simeq\SO(q)\times\Omega F_q$ as spaces for $q=7,8$.
The connectivity input is the classical Mather--Thurston bound
\cite[Theorem 3.3]{Flat}, which gives $(q+1)$-connectivity of $F_q$.
The proof of Theorem~\ref{A} uses neither the smooth Haefliger--Thurston conjecture nor
the nullity of an orbit in lower rank.

\newpage
\begin{maincor}[Oriented seven-plane bundles]\label{C}
Let $\xi$ be an oriented seven-plane bundle over a CW complex $X$.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item If $\dim X\le 11$, then the classifier of $\xi$ lifts through $\nu_7$.
\item If $\dim X=12$, it suffices for such a lift that
\[
 w_2(\xi)^6=w_2(\xi)^2w_4(\xi)^2=w_6(\xi)^2=0
 \quad\text{in }H^{12}(X;\Ftwo).
\]
These three vanishing conditions need not hold for a bundle admitting a lift.
\end{enumerate}
\end{maincor}

\begin{mainresult}[Lifting in ranks congruent to three modulo four]\label{D}
Let $q=4k+3$ with $k\ge0$. Every oriented real $q$-plane bundle over a CW complex of
dimension at most $q+4$ is isomorphic, as an oriented bundle, to the normal bundle of a
smooth Haefliger structure of codimension $q$. Equivalently, the inclusion
$B_q^{(q+4)}\hookrightarrow B_q$ lifts up to homotopy through $\nu_q$.
\end{mainresult}

Apply the bundle assertion to the restricted universal bundle for one direction of the
equivalence. For the other, use cellular approximation of classifying maps. Throughout,
lifts of classifiers are taken up to homotopy. Theorem~\ref{D} gives dimensions
$7,11,15,19$ in ranks $3,7,11,15$, respectively. It includes Corollary~\ref{C}(i). The
theorem makes no general assertion about nullity of the frame orbit in these ranks.

\paragraph{How the proofs fit together.}
The rational auxiliary space in \cite{K} gives a partial section through dimension eleven
in rank seven and proves Theorem~\ref{D} in the same way. To control the next obstruction,
we compare that section with actual lifts on the three projective tests in \S\ref{tests}.
We show in \S\ref{comparison} that twice each obstruction value is zero. In \S\ref{sphere}
we factor the entire auxiliary orbit through $S^{11}$ and compute its coefficient before
mapping to the integral fiber. The factor of two in this computation kills the obstruction
values. Section~\ref{eight} treats rank eight and finite regularity.
Appendix~\ref{projective} supplies the projective construction, and
Appendix~\ref{riemannian} treats the separate Riemannian question.

\paragraph{Relation to earlier work.}
Hurder's product theorem and its proof \cite[Theorem 1.1 and \S2]{Product} contract the
orbit one factor at a time using the action on the fiber. In rank eight we need a section
for one factor and a previously contracted restriction for the stabilizer. The octonionic
left multiplications do not form a subgroup. We explain in \S\ref{eight} why the dimension
bound in Hurder's theorem with classical connectivity $N=9$ excludes all multiplication
equivalences of the indicated kind in rank eight. In rank four the quaternionic argument
already follows from Hurder's method and his connectivity theorem. We record its
implications for the ranges of two Riemannian nontriviality statements.

The earlier connectivity criterion \cite[Theorem 1.1]{K} requires $11$-connectivity in
both ranks seven and eight. The classical bounds are eight and nine. A public manuscript
\cite{Smooth} states a stronger connectivity result which, together with that criterion,
would imply both conclusions. Its companion \cite{Frame} treats orbit nullity through rank
six under the stronger hypothesis. We use only the classical bound and the geometry of
smooth germs.

Theorem 1.2 of \cite{Q5} gives a lift through dimension $q+3$ in every rank.
Theorem~\ref{D} raises this bound by one in the indicated ranks using the construction of
\cite{K}. The stronger $2q$-connectivity assertion in \cite{Smooth}, if established, would
separately imply lifts through dimension $2q+1$ by obstruction theory. We prove sharpness
of Theorem~\ref{D} at $q=3$ and leave sharpness in higher ranks open.

The sentence preceding F.2.5 in the 1992 problem list \cite{List} states that F.2.1 and
the rational injectivity question F.2.5 are equivalent, referring to J.~Petro (reference
40 there) and to Hurder's F.5.4. The discussion of Problem 14.5 in \cite{Problems}
describes injectivity through twice the codimension as a consequence of a solution to the
preceding geometric problem, using products. We have not verified a fixed-codimension
converse in the smooth category. Such a converse would give the rank-seven conclusion from
\cite[Theorem 1.3]{Q5}.

\paragraph{A limitation of rational injectivity.}
Consider general maps to $B_7$ with highly connected fiber. Choose $\alpha:S^{12}\to B_7$
with $N=\langle p_3,\alpha_*[S^{12}]\rangle\ne0$, possible by the spherical detection used
in Proposition~\ref{detect}. Let $\psi:B_7\to K(\Q/\Z,12)$ represent the image of
$p_3/(2N)$ under reduction modulo $\Z$. The projection $\fib(\psi)\to B_7$ has fiber
$K(\Q/\Z,11)$ and is a rational equivalence, yet its connecting map $\Omega\psi$ takes the
adjoint of $\alpha$ to $1/2$ modulo $\Z$.

Even primewise completed sections are available. The coefficient sequence identifies the
total space up to homotopy with the homotopy fiber of the difference map $B_7\times
K(\Z,12)\to K(\Q,12)$ formed from $p_3/(2N)$ and the coefficient inclusion. Its map to the
product has fiber $K(\Q,11)$, hence is a mod-$p$ homology equivalence for every prime $p$.
After Bousfield--Kan $p$-completion, compose the completed first-factor inclusion with a
homotopy inverse of the completed map to obtain a section. Pullback along the projection
kills the nonzero class of $\psi$, so the example fails the arbitrary-coefficient
injectivity of \cite[Theorem 1.3]{Q5}. It gives no counterexample for smooth germs.

We check functors on the original \'etale groupoids with their germ topologies. For the
resulting classifying spaces and maps we use CW models, for example functorial singular
realizations, and actual numerable principal bundles on these models. We impose no
Hausdorff assumption on the original arrow spaces.

\section{Three projective tests in rank seven}\label{tests}

By \cite[Theorem 2.1]{Q5}, the oriented bundle
\[
\eps^{k-1}\oplus\mathcal O(-1)_{\R}
\quad\text{over }\CP^{k}\quad(k\ge2)
\]
lifts through $\nu_{k+1}$. Here $\eps^j$ is a trivial real $j$-plane. We give the
construction in Appendix~\ref{projective}. For $\CP^2$ we can use just the underlying real
plane of the tautological line, since $F_2$ is 3-connected and the base has dimension
four.

Apply \cite[Proposition 3.1]{Q5} at weight three. Its cost
$c(\lambda)=2\sum_i\lambda_i+\#\{i:\lambda_i\ge2\}$ gives all three partitions in rank
seven.

\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}cclc@{}}
\toprule
$i$ & Partition & Test manifold $M_i$ & Ranks before padding \\
\midrule
1 & $(3)$ & $\CP^6$ & $7$ \\
2 & $(2,1)$ & $\CP^4\times\CP^2$ & $5+2$ \\
3 & $(1,1,1)$ & $(\CP^2)^3$ & $2+2+2$ \\
\bottomrule
\end{tabular}
\end{center}

Set $B=B_7$. On each product take the external direct sum of the indicated bundles and pad
to rank seven. Product germs have block diagonal derivatives. A trivial line comes from an
identity germ. Thus each classifier $b_i:M_i\to B$ has an actual homotopy lift to $E_7$.
In particular these are maps from twelve-dimensional complexes with only even cells. We
use their even-dimensional cells in \S\ref{comparison}.

In rank seven, Theorems 1.2 and 1.3 of \cite{Q5} give lifting through dimension ten and
injectivity in cohomology with arbitrary coefficients through degree fifteen. These
statements leave open the comparison of partial sections for the degree-twelve
obstruction. We use the lifted tests themselves.

\paragraph{Dual classes.} Let $c_i=(b_i)_*[M_i]\in H_{12}(B;\Z)$ with complex
orientations. The weight-three monomial symmetric functions of \cite{Q5} are
\[
u_1=p_1^3-3p_1p_2+3p_3,\qquad
u_2=p_1p_2-3p_3,\qquad
u_3=p_3.
\]

Throughout, $p_j$ denotes the universal Pontryagin class, and $u_1$ is the third power sum
in the squared roots. On a product the total Pontryagin class is $\prod_j(1+x_j^2)$ with
$x_j$ the hyperplane classes from its factors. Equivalently, evaluating
$(p_1^3,p_1p_2,p_3)$ in the displayed order of tests gives
\[
\begin{pmatrix}1&0&0\\3&1&0\\6&3&1\end{pmatrix},
\qquad
\langle u_j,c_i\rangle=\delta_{ij}.
\]
Indeed the evaluation extracts the coefficient of $\prod_j x_j^{2\lambda_j}$, once for the
matching monomial symmetric function and zero for the others.

In particular the $u_i$ form a basis of rational cohomology in degree twelve by the
Pontryagin presentation \cite[Chapter 7]{BCM}. We shall expand an obstruction with
rational vector space coefficients in this basis before changing its coefficients.

\section{A partial section and its next obstruction}\label{partial}

\paragraph{The auxiliary space.}
Put $G=\SO(q)$, $B=BG=B_q$ and $F=F_q$. The linear germs give sections of the completed
normal map at every prime \cite[Lemma 2.1]{K}. The input there is the decomposition of
Jackowski, McClure and Oliver \cite[\S2, before Definition 2.2]{JMO}. Its orbit category
uses all $G$-maps between orbits of $p$-stubborn subgroups and has finite morphism sets.
The projection from the homotopy colimit of the spaces $EG/P$ to $BG$ is a mod-$p$
homology equivalence.

Apply \cite[Lemmas 3.1 and 3.2]{K} with connectivity $c=q+1$. We obtain a $q$-connected
rational space $A$ and a right $G$-equivariant map $v:A\to F$. We use the fibration
replacement over $B$ throughout. A lift to that model is equivalent to a homotopy lift to
the original total space. In the proof of \cite[Lemma 3.2]{K}, the projection $r:C\to E_q$
is a map over $B$. The bundle models are
\[
 A=C\times_B EG,\qquad F=E_q\times_B EG,\qquad v(c',e)=(r(c'),e).
\]
Right translation on the second coordinate gives $v(yg)=v(y)g$ as an equality. The
homotopy fiber calculations establishing rationality and connectivity of $A$ concern its
underlying space. They use the completion sequence and arithmetic square for spaces
\cite[Theorems 11.1.1, 11.1.2 and 13.1.4]{MP} and require no finite generation of the
homotopy groups of $F$. We retain the bundle models for all orbit homotopies. For
$a(g)=y_0g$ in $A$, the map $va$ represents $\iota_q$.

\paragraph{Sections and lifts.} For a principal right $G$-bundle $Q\to X$ and a right
$G$-space $Z$, sections of $(Q\times Z)/G\to X$ for the diagonal action correspond to
equivariant maps $Q\to Z$. For $Z=F$ this is the usual lifting problem. Indeed a map $Q\to
F=\nu_q^*EG$ descends to a map $X\to E_q$ identifying $Q$ with the induced principal
bundle. Conversely a homotopy lift of the classifier gives such an isomorphism and hence
an equivariant map.

Write $Q_j$ for the restriction over $X^{(j)}$. We use cellular obstruction theory for
fibrations \cite[Theorem 7.37, p.~190]{DK}. Given a section through dimension $j-1$, its
next obstruction has coefficients in $\pi_{j-1}Z$. The fibers here are simply connected,
and the connected structure group acts trivially on these groups. In particular the fiber
is $(j-1)$-simple, so the obstruction cochain of the chosen partial section is a cocycle
on $X$. Its class may depend on the section. Vanishing allows an adjustment on $X^{(j-1)}$
relative to $X^{(j-2)}$ followed by extension to $X^{(j)}$. On each $j$-cell choose a
section of the principal bundle over the characteristic disk. Its boundary is a map
$S^{j-1}\to Q_{j-1}$. Composition with the equivariant map into $Z$ gives the obstruction
value, up to orientation. This description gives naturality in $Z$ and the usual cellular
pullback of obstruction classes.

\begin{proof}[Proof of Theorem~\ref{D}] Take $Q=EG$ and $Z=A$. For $q=4k+3$, connectivity
gives a section through dimension $q+1$. The next three obstruction groups are
\[
 H^j(B;\pi_{j-1}A),\qquad j=q+2,q+3,q+4.
\]
They vanish. Indeed the homology of $B\SO(q)$ in these degrees is torsion by the rational
Pontryagin presentation in odd rank. The coefficients are rational vector spaces, so both
the Hom and Ext terms vanish. We compute each obstruction on the full base, even at the
last step. Fix a resulting equivariant map $(EG)_{q+4}\to A$. Composing with $v$ gives the
desired lift. Cellular approximation gives the claim for arbitrary CW bases of the stated
dimension. This also proves Corollary~\ref{C}(i).
\end{proof}

\paragraph{Sharpness in rank three.} At $q=3$ the three stages above have degrees 5, 6 and
7. To see the limit of the smooth lifting statement, put
\[
 \xi=\eps^1\oplus\mathcal O(-1)_{\R}
 \quad\text{on }\CP^4 .
\]
For the hyperplane class $x$ we have $p_1(\xi)=x^2$, hence $p_1(\xi)^2=x^4\ne0$ over $\R$.
But $\nu_3^*(p_1^2)=0$ by Bott vanishing for the universal normal map \cite[p.~2]{Rigid},
since $8>2\cdot3$. Here the class $p_1^2$ comes from $BO(3)$, so the universal vanishing
pulls back to the oriented classifier. Thus this oriented three-plane bundle has no smooth
lift. The bound seven is optimal for arbitrary CW bases in rank three. The same
obstruction applies at every integer regularity $r\ge2$. Indeed, a $C^r$ Haefliger
structure on $\CP^4$ can be represented by a germ of a foliation near the zero section
transverse to the fibers of the prescribed bundle \cite[p.~9]{Meigniez}. Its normal bundle
restricts along that section to the prescribed bundle by transversality. Pulling back Bott
vanishing for $C^2$ foliations \cite[p.~23]{Problems} along the section gives the same
contradiction. The positive lifting assertion at finite regularity follows in
Corollary~\ref{reg}. At $r=1$ lifts exist in all dimensions by Tsuboi's theorem
\cite{Tsuboi}.

\paragraph{The fixed obstruction in rank seven.} For the rest of
\S\S\ref{partial}--\ref{sphere} put $q=7$. Retain the single equivariant map
$s:(EG)_{11}\to A$ just constructed. Write
\[
 o_A\in H^{12}(B;\pi_{11}A),\qquad
 o_F=v_*o_A\in H^{12}(B;\pi_{11}F)
\]
for the obstructions of $s$ and $vs$, respectively. By \S\ref{tests} and the universal
coefficient theorem with rational vector space coefficients,
\[
 o_A=\sum_{i=1}^3 u_i a_i,\qquad
 a_i=\langle o_A,c_i\rangle\in\pi_{11}A,\qquad
 o_F=\sum_{i=1}^3 u_i v_*a_i. \tag{1}\label{coeff}
\]
Here $u_i a_i$ denotes change of coefficients from $\Z$ by $1\mapsto a_i$. The last
equality holds in cohomology, including any possible torsion contribution. It follows by
applying $v_*$ to the first equality. No choice of a splitting of the universal
coefficient sequence for $\pi_{11}F$ is required. We use the same $s$ on the tests and on the
clutching sphere of \S\ref{sphere}.

\section{Comparing two partial sections on the same test}\label{comparison}

\begin{lemma}\label{two} Each coefficient $v_*a_i\in\pi_{11}F$ in \eqref{coeff} is killed by two.
\end{lemma}

\begin{proof} Choose a cellular representative $b_i:M_i\to B$ of the classifier of one
test. Let $Q=b_i^*EG$. There are two $G$-maps to compare. Pulling back $vs$ gives
$s_0:Q_{11}\to F$. The actual lift in \S\ref{tests} gives $s_1:Q\to F$. We have
$Q_{11}=Q_{10}$ and $Q_9=Q_8$ since all base cells are even. The two maps on $Q_8$ are
equivariantly homotopic. Indeed a homotopy of the corresponding sections is constructed
over the relative cylinder of the eight-skeleton, whose cells have dimension at most nine,
and $F$ is 8-connected. We do not assume agreement over $Q_{10}$.

Choose a basepoint $x$ of $F$ and write $R=\Sigma^\infty(F,x)$. Forget equivariance. The
two maps on $Q_{10}$ yield stable maps $\Sigma^\infty(Q_{10})_+\to R$, with the added
basepoint sent to $x$. The inclusions of the restricted bundles over the base skeleta are
cofibrations, by the disk attachments trivialized over each cell. The stable difference
restricts to zero on $(Q_8)_+$ and hence factors stably through
\[
 Q_{10}/Q_8\cong\bigvee_{\text{10-cells of }M_i} S^{10}\wedge G_+ .
\]
Here and below we take suspension spectra of these quotients when working stably. The
quotient description follows by trivializing $Q$ on characteristic disks. There are
finitely many cells. There is a splitting of $\Sigma^\infty G_+$ using the identity
element and the augmentation. Thus
\[
 \pi_{11}^s(S^{10}\wedge G_+)
 =\pi_1^s(G_+)
 \cong\pi_1^s(S^0)\oplus\widetilde H_1(G;\Z)
 \cong\Z/2\oplus\Z/2.
\]
The reduced summand uses stable Hurewicz for the connected space $G=\SO(7)$.

Choose a section of $Q$ on a characteristic twelve-disk. Its boundary $\delta:S^{11}\to
Q_{10}$ computes the obstruction value of $s_0$ as $[s_0\delta]$. The map $s_1\delta$
extends over the disk. Let $c:(Q_{10})_+\to Q_{10}/Q_8$ be collapse and let $h$ be a
stable factor of the difference through $c$. Any such factor suffices, since its composite
with $c$ is the fixed stable difference. On the attaching sphere we have
\[
 \operatorname{st}[s_0\delta]-\operatorname{st}[s_1\delta]
 =h\circ\Sigma^\infty(c\delta_+).
\]
Here $c\delta_+$ has domain $S^{11}_+$. The sphere spectrum summand contributes zero since
both the quotient spectrum and $R$ have zero $\pi_0$. The remaining component of
$\Sigma^\infty(c\delta_+)$ is killed by two by the calculation above. The second term on
the left vanishes by extension across the disk, so $2\operatorname{st}[s_0\delta]=0$. By
Freudenthal suspension \cite[p.~6]{Rognes}, stabilization is injective on $\pi_{11}F$
since $F$ is 8-connected. The choice of paths for basepoints has no effect since $F$ is
simply connected.

Twice the obstruction cochain therefore vanishes on every top cell. Each test has one
top cell and no eleven-cells, so evaluation on the fundamental class identifies
$H^{12}(M_i;\pi_{11}F)$ with $\pi_{11}F$. By naturality the obstruction class is
$b_i^*o_F$, so evaluating on $[M_i]$ gives $2v_*a_i=0$. This comparison uses the lift of
the test to $E_7$ only. No lift of the test into the auxiliary construction is required.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{C}(ii)] By \eqref{coeff} and the lemma, $o_F$ is the
image of $(\bar u_1,\bar u_2,\bar u_3)$ under the coefficient homomorphism
$(\Z/2)^3\to\pi_{11}F$ with values $v_*a_i$ on the standard basis. Since $\rho_2
p_i=w_{2i}^2$ \cite[Corollary 9.4(i)]{BCM},
\[
 \bar u_1=w_2^6+w_2^2w_4^2+w_6^2,\qquad
 \bar u_2=w_2^2w_4^2+w_6^2,\qquad \bar u_3=w_6^2.
\]
For a cellular classifier $f:X\to B$ on a twelve-dimensional complex, the equality
\[
 f^*o_F=\sum_{i=1}^{3}(v_*a_i)_*(f^*\bar u_i)=0
 \quad\text{in }H^{12}(X;\pi_{11}F)
\]
is the criterion for extending the pulled-back section $vs$ after allowing a change on the
eleven-skeleton relative to the ten-skeleton. Here $(v_*a_i)_*$ denotes the change of
coefficients sending $1\in\Z/2$ to $v_*a_i$. We make no necessity claim for a lift whose
restriction to the ten-skeleton is unconstrained.

The hypotheses of Corollary~\ref{C}(ii) make all three $f^*\bar u_i$ zero. The resulting
section gives the desired lift by \S\ref{partial}. In the first projective test the bundle
lifts even though $w_2^6\ne0$, so the three conditions are not necessary.
\end{proof}

\section{The top sphere and the proof of Theorem A}\label{sphere}

Take $a:G\to A$ to be the orbit through the value of $s$ at a chosen point of the
principal fiber over the basepoint. We identify the coefficient of this orbit before
applying $v$.

\begin{lemma}\label{factor}
There are maps $p:G\to S^{11}$ and $b:S^{11}\to A$ such that
\[
 a\simeq b p,\qquad
 [b]=\pm 2(3a_1-3a_2+a_3)\in\pi_{11}A .
\]

\end{lemma}

\begin{proof} Let $p$ be the projection to the manifold $T=V_{7,2}$ of ordered orthonormal
two-frames in $\R^7$ followed by the degree-one collapse of the complement of an oriented
ball to a point. Write $\omega$ for the orientation of $S^{11}$. The rational cohomology
suspension satisfies
\[
 \sigma p_3=\pm 2p^*\omega\quad\text{in }H^{11}(G;\Q). \tag{2}\label{susp}
\]
Indeed Borel and Hirzebruch \cite[Appendix II, \S\S30.10--30.11, pp.~376--378]{BH} give
the transgression of twice the orientation on $V_{7,2}$ to $p_3$ up to sign and torsion
indeterminacy. Pull back to the universal principal bundle and work rationally. The
pullback of the orientation to $G$ generates a direct summand in integral cohomology by
the same reference. A reversal of the loop convention changes only the sign.

As in \cite[Lemma 4.1]{K}, choose based representatives $\gamma_j:S^j\to G$ of rational
homotopy generators for $j=3,7,11$ so that multiplication in this order gives a rational
homology equivalence
\[
 M:S^3\times S^7\times S^{11}\longrightarrow G .
\]
Let $d=\deg(p\gamma_{11})$. It is nonzero, since $p^*\omega$ is rationally nonzero and the
degree-eleven rational homology of the product is generated by its last factor. Let
$\alpha:S^{12}\to B$ classify the clutching function $\gamma_{11}$. By adjunction and
\eqref{susp} we have $N=\langle p_3,\alpha_*[S^{12}]\rangle=\pm2d$.

\smallskip
\noindent\emph{A direct check of the coefficient.}
Let $\xi$ be the oriented seven-plane bundle classified by $\alpha$, and write $P=S(\xi)$
and $T_\xi=V_2(\xi)$. The Gysin sequence of $\pi:P\to S^{12}$ gives generators $u\in
H^6(P;\Z)$ restricting to the oriented generator on the fiber and $v_0\in H^{12}(P;\Z)$
pulled back from the base. Also $H^7(P;\Z)=0$. For the vertical tangent bundle $\tau$ we
have $\tau\oplus\eps^1\cong\pi^*\xi$ and $e(\tau)=2u$, since the Euler number of $S^6$ is
two. Hence
\[
 4u^2=e(\tau)^2=p_3(\tau)=Nv_0.
\]
Since $T_\xi=S(\tau)$, a second Gysin sequence gives
\[
 H^{12}(T_\xi;\Z)
 \cong H^{12}(P;\Z)/(2u\,H^6(P;\Z))
 \cong \Z/(N/2)\Z.
\]
Alternatively, trivialize $T_\xi$ over the two hemispheres. On the overlap $S^{11}\times
V_{7,2}$, the two fiber orientation classes restrict to elements of $H^{11}$ with
coordinates $(0,1)$ and $(\pm d,1)$. Indeed the transition acts by rotations on each
fiber, and evaluation at a fixed two-frame gives the projection of the clutching map, of
degree $\pm d$ after collapse. The pieces have zero $H^{12}$ since $\dim V_{7,2}=11$. The
cokernel in Mayer--Vietoris gives $H^{12}(T_\xi;\Z)\cong\Z/d\Z$. Comparing the two
calculations yields $N=\pm2d$.

\smallskip
\noindent\emph{Evaluation and factorization.}
Use the CW structure of $S^{12}$ with one vertex and one twelve-cell. Choose a based
cellular representative of $\alpha$. The pulled-back partial section on the
eleven-skeleton is specified just at the vertex. In a trivialization over the twelve-disk
its obstruction is $[a\gamma_{11}]$ up to sign, since the boundary of the disk section is
the clutching map in the principal fiber. By naturality and \eqref{coeff},
\[
 [a\gamma_{11}]
 =\pm\langle \alpha^*o_A,[S^{12}]\rangle
 =\pm N(3a_1-3a_2+a_3).
\]
Indeed all products of positive-degree classes vanish on the sphere and the coefficients
of $p_3$ in the three $u_i$ are $3,-3,1$.

It remains to pass from the sphere calculation to the entire map. The two lower orbit
restrictions contract in $A$ by 7-connectivity. Acting on each contraction by the
remaining factors on the right gives
\[
 aM\simeq(a\gamma_{11})\operatorname{pr}_3 .
\]
Choose $b:S^{11}\to A$ representing $[a\gamma_{11}]/d$ in the rational vector space
$\pi_{11}A$. Let $D_d:S^{11}\to S^{11}$ have degree $d$. After composition with
the rationalization $S^{11}\to K(\Q,11)$, the maps $pM$ and
$D_d\operatorname{pr}_3$ agree up to homotopy. Their degree-eleven classes
agree on the last sphere, which generates the rational homology in that degree.
Since $A$ is rational, $b$ extends up to homotopy over this rationalization.
It follows that
\[
 bpM\simeq bD_d\operatorname{pr}_3
       \simeq(a\gamma_{11})\operatorname{pr}_3\simeq aM .
\]
Precomposition with $M$ is bijective on homotopy classes with target $A$
by rational locality \cite[Theorems 6.1.1 and 6.1.2]{MP}. Thus $a\simeq bp$
on the whole group. In $\pi_{11}A$ the calculation on the clutching sphere gives
\[
 [b]=\frac{[a\gamma_{11}]}{d}
    =\pm\frac{N}{d}(3a_1-3a_2+a_3)
    =\pm 2(3a_1-3a_2+a_3). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}] Lemma~\ref{two} gives
\[
 [vb]=\pm\big(3(2v_*a_1)-3(2v_*a_2)+2v_*a_3\big)=0
 \quad\text{in }\pi_{11}F .
\]
Consequently $\iota_7\simeq va\simeq(vb)p\simeq *$ as an ordinary map. The division by $d$
took place entirely in $\pi_{11}A$. The proof requires neither cancellation in $\pi_{11}F$
nor detection of a map on the whole group by its homotopy homomorphisms.
\end{proof}

\newpage
\section{Passing from seven to eight}\label{eight}

\begin{lemma}[Section and stabilizer]\label{stab} Let a topological group $G'$ act
continuously on the right on a path connected space $Z$, let $K\le G'$ be a closed
subgroup with its subspace topology, and suppose the projection $G'\to G'/K$ has a
continuous section $s$. Fix $x\in Z$. If $u\mapsto xs(u)$ and $h\mapsto xh$ on $G'/K$ and
$K$ respectively are null-homotopic, then $g\mapsto xg$ is null-homotopic on $G'$.
\end{lemma}

\begin{proof} The homeomorphism $\Theta(u,h)=s(u)h$ has inverse $g\mapsto
(gK,s(gK)^{-1}g)$. Choose contractions $A(u,t)$ and $D(h,t)$ of the two indicated maps to
$x$, appending paths if needed. On the product put
\[
\mathcal H(u,h,t)=
\begin{cases}
 A(u,2t)h,&0\le t\le 1/2,\\
 D(h,2t-1),&1/2\le t\le 1.
\end{cases}
\]
The two pieces agree at $xh$. The endpoints are $x\Theta(u,h)$ and $x$. Transport this
homotopy by $\Theta^{-1}$.
\end{proof}

The action on the first contraction retains the full stabilizer variable. This is the step
that would fail for a general map from a product with null restrictions. Compare
\cite[Theorem 1.1 and \S2]{Product}. In this lemma the image of the section need not be a
subgroup, and the second contraction may come from a lower-rank argument even when $\dim
K$ exceeds the connectivity of $Z$.

\begin{corollary}\label{parallel} In the smooth problem, if $q\ge2$, $S^{q-1}$ is
parallelizable and $\iota_{q-1}$ is null-homotopic, then $\iota_q$ is null-homotopic.
\end{corollary}

\begin{proof} Use $\R^q=\R\oplus\R^{q-1}$, with inclusion $j(h)=1\oplus h$ of the first
unit vector's stabilizer. Taking the product of a smooth germ with the identity germ in
the new coordinate induces $\sigma:E_{q-1}\to E_q$. On objects send $y$ to $(0,y)$ and on
germs send a local representative $f$ to $(t,z)\mapsto(t,f(z))$ at $(0,y)$. This map is
continuous in the \'etale topology since locally one representative supplies all these
product germs. The derivative $1\oplus Df$ gives a homotopy commutative square
\[
\begin{array}{ccc}
 E_{q-1} &\xrightarrow{\sigma}& E_q\\
 \downarrow{\nu_{q-1}} && \downarrow{\nu_q}\\
 B\SO(q-1)&\xrightarrow{Bj}& B\SO(q).
\end{array}
\]
Compare \cite[diagram (12)]{Rigid}. Naturality of the connecting maps gives $\iota_q
j\simeq \sigma_F\iota_{q-1}$ for the induced map of fibers, with the same loop convention
in both dimensions. This contracts the stabilizer restriction. An oriented orthonormal
tangent frame on $S^{q-1}$ supplies a section of $\SO(q)\to S^{q-1}$ by adjoining the
radial unit vector as the first column. The orbit on that section contracts since
$\pi_{q-1}F_q=0$. Apply Lemma~\ref{stab}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{B}] Identify $\R^8$ with the octonions
$\mathbb{O}$ and the first unit vector with $1$. The bundle projection and a section are
given by
\[
p:\SO(8)\to S^7,\quad p(g)=g(1),\qquad
s(u)=L_u,\quad L_u(v)=uv .
\]
The multiplicative norm \cite{Baez} makes $L_u$ a real linear isometry. Its determinant is
$+1$ by connectedness and $L_1=I$. We have $L_u(1)=u$. This section does not preserve
multiplication, since $L_u L_v=L_{uv}$ for every pair of unit octonions would imply
associativity by real multilinearity. Its image is not closed under composition, since
evaluation at $1$ determines the only candidate for such a product. The section, together
with the stabilizer contraction from rank seven, suffices by Corollary~\ref{parallel}.
Here $\dim \SO(7)=21$, and only path connectedness and $\pi_7F_8=0$ are used for the
target in rank eight.
\end{proof}

\paragraph{A limitation of the subgroup criterion in rank eight.} A multiplication map
$\mu:K_1\times\cdots\times K_s\to \SO(8)$ from Lie subgroups of dimension at most nine
cannot be a homotopy equivalence. Indeed $p_3$ is an indecomposable generator in
$H^{12}(B\SO(8);\Q)$, so its cohomology suspension gives a nonzero primitive $u\in
H^{11}(\SO(8);\Q)$. For nonvanishing one can evaluate on the adjoint of a sphere detecting
$p_3$, as in Proposition~\ref{detect}. Primitivity follows by looping the representing map
to $K(\Q,12)$, which turns loop multiplication into addition up to homotopy. Thus
\[
 \mu^*u=\sum_i\operatorname{pr}_i^*(u|_{K_i})=0
\]
by dimension. This excludes the subgroup hypothesis of \cite[Theorem 1.1]{Product} at the
classical bound $N=9$. Lemma~\ref{stab} allows the 21-dimensional stabilizer precisely
because we already have its contraction.

\begin{corollary}[Regularity and loop spaces]\label{reg} Let $E_q^r,F_q^r,\nu_q^r$ denote
the analogous oriented spaces and normal classifier for $C^r$ germs. For
$r=1,2,\ldots,\infty$ and $q=7,8$ the connecting map $\iota_q^r$ is null-homotopic and
\[
\Omega E_q^r\simeq \SO(q)\times\Omega F_q^r
\]
as spaces. The lifts in Corollary~\ref{C} and Theorem~\ref{D} also hold through $\nu_q^r$
in their respective ranks and dimensions.
\end{corollary}

\begin{proof} As in \cite[\S6.1]{Q5}, the functor from smooth germs to $C^r$ germs fixes
objects and sends a representative to the same local diffeomorphism. It is continuous
since on each germ chart of a smooth representative it is the corresponding chart map in
the target. Derivatives agree. Thus the induced $j_r:E_q\to E_q^r$ satisfies $\nu_q^r
j_r\simeq\nu_q$ over the identity of $B\SO(q)$. The induced map of fibers carries the
smooth connecting map to $\iota_q^r$ up to based homotopy. The smooth contractions can be
based since $\SO(q)$ is well pointed and $F_q$ is simply connected. Composing gives the
contractions at finite regularity. The homotopy fiber of $\iota_q^r$ is $\Omega E_q^r$, so
the product follows by choosing a based null-homotopy. For every rank covered by
Corollary~\ref{C} or Theorem~\ref{D}, postcompose the smooth lifts with the corresponding
$j_r$. No connectivity bound at finite regularity is needed, even for $r=q+1$.
\end{proof}

\paragraph{Scope.} For $r=1$ the assertions already follow in all ranks from Tsuboi's
theorem \cite{Tsuboi} on weak contractibility of the framed space, also stated in
\cite[Theorem 4.5]{Classifying}. Our argument passes from smooth germs to every finite
integer $r\ge2$ by the same functor. In particular $r=2$ gives the rank-seven and
rank-eight cases of \cite[Problems 14.3 and 14.6]{Problems}. In the smooth category a
splitting compatible with the projection that delooped to a section of $\nu_q$ would make
$\nu_q^*$ injective in every degree. This contradicts Bott vanishing
\cite[p.~23]{Problems} for $p_1^m$ when $4m>2q$. Compare \cite[Remark 1.2]{Product}. We
claim no multiplicative splitting, integrable homotopy of foliations or improvement in the
connectivity of the framed spaces.

\clearpage
\appendix
\section{The projective construction}\label{projective}

We recall the proof of \cite[Theorem 2.1]{Q5} used in \S\ref{tests}. It realizes the
bundle $\eps^{k-1}\oplus\mathcal O(-1)_{\R}$ over $\CP^k$ for every $k\ge2$. For the germ
description see \cite[\S7]{Bott}. On a numerable cover we need local maps to transverse
space with transition germs satisfying the cocycle law. Near every point of an overlap the
germs must come from a single smooth local diffeomorphism. The nerve construction gives
the classifying map, with normal bundle given by its derivative transitions. Submersivity
of the local maps is unnecessary.

\paragraph{Transverse coordinates.} For a unit representative $u=(u_0,\ldots,u_k)$ of a
line in $\CP^k$ put $x_j=|u_j|^2$ for every $j$ in $\mathcal I=\{0,\ldots,k\}$. Write
$x=(x_1,\ldots,x_k)$, so $x_0=1-\sum_{j=1}^k x_j$. All index sets in this appendix are
subsets of $\mathcal I$. Take $0<\delta<1/(k+1)$ and a smooth $\rho$ zero on
$(-\infty,\delta]$ and positive above $\delta$. For $Y\in\R^k$ put
\[
Y_0=1-\sum_{j=1}^kY_j,\qquad
f_j(Y)=\frac{\rho(Y_j)}{\sum_{r=0}^k\rho(Y_r)}\quad (0\le j\le k).
\]
At least one coordinate including $Y_0$ is at least $1/(k+1)$, so these functions are
smooth on the entire ambient space and sum to one.

For a small contractible coordinate ball $U_a$ centered at $b_a$ retain
\[
 I_a=\{j\in \mathcal I:x_j(b_a)\ge 3\delta/4\}.
\]
The rule applies to index zero as well. Shrink the ball so $x_j>\delta/2$ throughout for
$j\in I_a$ and $x_j<\delta$ throughout for $j\notin I_a$. In particular an index with
$x_j=\delta$ at any point of the ball is retained. Such balls exist about every point, and
compactness supplies a finite subcover. Take a smooth unit section $u_a$ of the
tautological line and smooth arguments $t_{aj}$ for its retained coordinates, in turns.
Write $e(t)=\exp(2\pi i t)$ and put
\[
h_a=\sum_{j\in I_a} f_j(x)t_{aj},\qquad
v_a=u_a e(-h_a),\qquad z_a=\overline{(u_a)_k}\,e(h_a).
\]
Use the transverse map $s_a=(x_1,\ldots,x_{k-1},z_a)$ to $\R^{k-1}\times\C$. Then
$r(X,Z)=(X,|Z|^2)$ satisfies $rs_a=x$.

\paragraph{Transition germs.} Locally on an overlap write $u_b=e(c_{ba})u_a$ with a smooth
real branch and form
\[
n_{ba,j}=t_{bj}-t_{aj}-c_{ba}\in\Z,\qquad
g_{ba}(Y)=\sum_{j\in I_a\cap I_b} n_{ba,j} f_j(Y).
\]
The integers for common indices are locally constant. Write $I_{ab}=I_a\cap I_b$ and set
\[
 O_{ab}=\{Y\in\R^k:Y_j<\delta\text{ for every }j\in \mathcal I\setminus I_{ab}\}.
\]
The condition includes $Y_0$ when $0\notin I_{ab}$. This open set contains $x(U_a\cap
U_b)$ since an omitted index is omitted in at least one chart. On $O_{ab}$ every omitted
weight is identically zero, so
\[
 \sum_{j\in I_{ab}}f_j=1,\qquad
 \sum_{j\in I_{ab}}df_j=0.
\]
Restricting both phase sums to $I_{ab}$ now gives
\[
 h_b-h_a=\sum_{j\in I_{ab}}f_j(x)(c_{ba}+n_{ba,j})
 =c_{ba}+g_{ba}(x).
\]
Hence $v_b=e(-g_{ba}(x))v_a$ and $z_b=e(g_{ba}(x))z_a$. One fixed representative
\[
T_{ba}(X,Z)=(X,e(g_{ba}(r(X,Z)))Z)
\]
takes $s_a$ to $s_b$ locally. It preserves $r$, so negating the phase gives its inverse.
Replacing the branch $c_{ba}$ by $c_{ba}+m$ for $m\in\Z$ subtracts $m$ from $g_{ba}$ on
$O_{ab}$. Thus $T_{ba}$ is unchanged throughout $r^{-1}(O_{ab})$.

On a triple overlap let $O_{abc}=O_{ab}\cap O_{bc}\cap O_{ac}$. There all three sums
reduce to $I_a\cap I_b\cap I_c$, whose weights sum to one. For each such index
$n_{cb,j}+n_{ba,j}-n_{ca,j}=-c_{cb}-c_{ba}+c_{ca}$ is the same integer. Thus
$g_{cb}+g_{ba}-g_{ca}$ is constant integral on $O_{abc}$ for these local choices. Since
$r$ is invariant, $T_{cb}T_{ba}=T_{ca}$ on $r^{-1}(O_{abc})$, a transverse neighborhood
even at $Z=0$.

\paragraph{The normal bundle.} At a base point $b$ write $y_a=s_a(b)$. On a tangent vector
$w=(U,V)$ the derivative is
\[
DT_{ba}|_{y_a}w=
\big(U,e(g_{ba}(x))(V+2\pi i z_a\,dg_{ba}|_x(dr_{y_a}w))\big).
\]
The shear has determinant one since $dr_{(X,Z)}(0,2\pi i Z)=0$ everywhere. The rotation
has determinant one as well. Define ambient covectors $\beta_a=\sum_{j\in
I_a}t_{aj}df_j|_x$. Using the differential identity on $O_{ab}$ gives the equality of
ambient covectors
\[
 \beta_b-\beta_a=\sum_{j\in I_{ab}}(c_{ba}+n_{ba,j})\,df_j|_x
 =dg_{ba}|_x .
\]
The orientation-preserving linear isomorphisms into $\R^{k-1}\oplus\mathcal O(-1)$ given
in local charts by
\[
w\longmapsto
\big(U,v_a(V-2\pi i z_a\,\beta_a(dr_{y_a}w))\big)
\]
agree under the derivative transitions. Indeed $dr_{y_b}DT_{ba}=dr_{y_a}$, the phase
cancels against the change in $v_a$, and the derivative shear replaces $\beta_b$ by
$\beta_b-dg_{ba}|_x=\beta_a$. The determinant check applies to these shears too. This
proves the claimed oriented normal bundle including at zeros of $z_a$. \hfill$\square$

\clearpage
\section{A rank-four exception in the Riemannian case}\label{riemannian}

Use the oriented Riemannian normal classifier and its ordinary connecting map
\[
\nu^R_q:BR\Gamma_q^+\to B\SO(q),\qquad
F^R_q=\operatorname{hofib}(\nu^R_q),\qquad
\delta_R:\SO(q)\to F^R_q
\]
in the sense of \cite[\S2]{Riem}. This groupoid allows local isometries between varying
Riemannian metrics. It is distinct from the fixed Euclidean model and the smooth
classifier of \S\ref{intro}. We record the rank-four consequence of Hurder's own arguments
because the ranges of two nontriviality statements include this rank.

\begin{corollary}[Hurder's connectivity and product arguments]\label{four} The map
$\delta_R:\SO(4)\to F^R_4$ is null-homotopic. Consequently it induces zero on reduced
homology with any constant coefficients, and
\[
\Omega BR\Gamma_4^+\simeq \SO(4)\times\Omega F^R_4
\]
as spaces.
\end{corollary}

\begin{proof} By \cite[Theorem 2.3]{Riem}, $F^R_4$ is 3-connected. See also \cite[Theorems
1.1 and $1.1'$, pp.~485--486]{H81} for the Riemannian and general structure-group
statements. As in \S\ref{intro}, a frame in the pullback of $E\SO(4)$ identifies the
connecting map with an orbit up to inversion.

Identify $\R^4$ with the quaternions. The subgroups $K_1=\mathrm{Sp}(1)$ acting by left
multiplication and $K_2=\operatorname{Stab}(1)\cong \SO(3)$ both have dimension three.
Multiplication and its inverse are
\[
\begin{aligned}
S^3\times K_2 &\longrightarrow \SO(4), &(u,h)&\longmapsto L_u h,\\
\SO(4)&\longrightarrow S^3\times K_2, &g&\longmapsto(g(1),L_{g(1)}^{-1}g).
\end{aligned}
\]
These maps are smooth. Quaternionic associativity makes the left multiplications a
subgroup. The hypotheses of Hurder's product theorem \cite[Theorem 1.1]{Product} hold with
$N=3$. The theorem states the loop-space decomposition. Its proof in \cite[\S2]{Product}
gives the null-homotopy itself. Both factor orbits contract by connectivity, and acting on
the first contraction by $h$ reduces the entire orbit to the second one, as in
Lemma~\ref{stab}.
\end{proof}

\paragraph{The two ranges.} The comparisons below concern the linked author texts and
arXiv versions. The wording in the final publisher editions has not been checked. In the
author's manuscript \cite[Proposition 3.5]{Product}, the Riemannian connecting map is
asserted to be homologically essential for $q\ge3$. The even case $q=2k+2$ of the proof
uses $4k>q$ for $k>1$. At $q=4$ one has equality. Corollary~\ref{four} excludes this rank
from the stated range. The smooth result \cite[Proposition 3.1]{Product} already uses the
same rank-four factorization and is unaffected.

The version history of \emph{Characteristic classes for Riemannian foliations} distinguishes opposite assertions. \href{https://arxiv.org/pdf/0806.3589v1}{Version 1} (p.~4) and \href{https://arxiv.org/pdf/0806.3589v2}{version 2} (p.~4) formulate nullity for all $q\ge2$ as Conjecture 2.5. Version 3 \cite[Theorem 2.5, p.~4]{Riem} and the author's proceedings manuscript \cite[Theorem 2.5]{Proc} assert non-nullity for $q\ge3$. The connectivity and non-nullity assertions of Theorems 2.3 and 2.5 in the latter versions concern the same fiber and connecting map. Given Theorem 2.3, the rank-four case of that non-nullity assertion fails by Corollary~\ref{four}.

The detection argument \cite[p.~9]{Riem} imposes $j>q/4$. For an indecomposable
Pontryagin generator we also need $j<q/2$, giving $q/4<j<q/2$ for the transgression in
degree $4j-1$. Equivalently, the single exterior generators in the 1981 paper
\cite[p.~486]{H81} have indices from $\lfloor q/4\rfloor+1$ to $\lfloor(q-1)/2\rfloor$.
For $q=4$ these bounds are 2 and 1. Even the least degree allowed by the lower bound is
seven, above $\dim \SO(4)=6$. The Euler class in rank four also has degree four, so it too
is outside the strict vanishing range. Failure of this test alone would leave nullity
undecided. Corollary~\ref{four} supplies the contraction. We make no assertion about an
integrable homotopy on the entire foliated product.

\begin{proposition}[The remaining cases of Hurder's range]\label{detect} For $q=3$ and
every $q\ge5$, the map $\delta_R$ is nonzero on reduced real homology. Thus four is the
unique exception among $q\ge3$.
\end{proposition}

\begin{proof} We give a homotopy-fiber formulation of the detection argument. Put
$j=\lfloor(q-1)/2\rfloor$. For odd $q=2k+1$ we have $j=k$ and $4k>2k+1$ for $k\ge1$. For
even $q=2k+2$ we have $j=k$ and $4k>2k+2$ for $k\ge2$. In either case $q<4j$ and $j<q/2$.

Let $p:B\SO(q)\to K(\R,4j)$ represent the real Pontryagin class $p_j$. By Pasternack
vanishing in its universal form \cite[Theorem 3.1]{Proc}, $(\nu_q^R)^*p_j=0$. Choose a
based null-homotopy of $p\nu_q^R$. It makes the square
\[
\begin{array}{ccc}
 BR\Gamma_q^+ &\longrightarrow& *\\
 \downarrow{\nu_q^R} &&\downarrow\\
 B\SO(q)&\xrightarrow{p}& K(\R,4j)
\end{array}
\]
homotopy commutative. The induced map of vertical homotopy fibers
\[
 d:F_q^R\longrightarrow \Omega K(\R,4j)
\]
satisfies $d\delta_R\simeq\Omega p$ under $\SO(q)\simeq\Omega B\SO(q)$, up to inversion.
Indeed, model a point of the fiber by $(y,\gamma)$ with $\gamma$ a path from $\nu_q^R(y)$
to the basepoint. Follow the chosen null-homotopy at $y$ backwards and then follow
$p\gamma$. For $y$ the basepoint the first path is constant, giving the asserted
restriction.

For $1\le j<q/2$ the rational $p_j$ is a polynomial generator of the rational cohomology
of $B\SO(q)$ \cite[Chapter 7]{BCM}. In odd rank $2m+1$ use $p_1,\ldots,p_m$. In even rank
$2m$ use $p_1,\ldots,p_{m-1}$ and the Euler class, so that $p_m$ is excluded. For
spherical detection write $x_1,\ldots,x_s$ for this entire list of rational generators,
with $d_i=|x_i|$. Use the rational comparison
\[
 \Phi=(x_1,\ldots,x_s):B\SO(q)\longrightarrow
 \prod_{i=1}^{s} K(\Q,d_i).
\]
All $d_i$ are even, so the target has polynomial rational cohomology on the fundamental
classes and $\Phi$ induces a rational cohomology isomorphism. The factors are indexed by
generators, including separate factors for equal degrees. Both spaces are simply connected
of finite rational type. Rational Whitehead thus gives an isomorphism on rational homotopy
groups. Take the preimage of a generator in the $p_j$ coordinate and clear denominators to
obtain a sphere $\alpha:S^{4j}\to B\SO(q)$ with nonzero rational $p_j$ evaluation.

Now extend coefficients along $\Q\hookrightarrow\R$. The real class represented by $p$ in
the fiber square still has nonzero evaluation on $\alpha$. Thus $\Omega p$ composed with
the adjoint of $\alpha$ pulls the fundamental real class of $K(\R,4j-1)$ back
nontrivially. Since $\Omega p\simeq d\delta_R$ up to the stated convention, $\delta_R$
carries a spherical homology class nontrivially over $\R$.
\end{proof}

\paragraph{Scope of the subgroup argument.} A multiplication equivalence from compact
connected Lie subgroups of dimension at most $q-1$ would force $d_q\le q-1$, where $d_q$
is the largest rational homotopy degree of $\SO(q)$. Indeed rational homotopy generators
of a compact connected Lie group have degrees bounded by its dimension, by its rational
exterior cohomology and the rational Hurewicz identification with primitives. The rational
equivalence transfers the bound. The degrees for $\SO(q)$ in \cite[Lemma 4.1]{K} are
$d_2=1$, $d_q=2q-3$ for odd $q\ge3$, and $d_q=2q-5$ for even $q\ge4$. Hence this dimension
condition at Riemannian connectivity $q-1$ holds precisely for $q=2,4$. This dimension
argument limits the subgroup method. Proposition~\ref{detect} supplies the separate
non-nullity argument.

\clearpage
\phantomsection
\pdfbookmark[1]{References}{references}

\end{document}